\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Real and complex excitation gaps for flat Neumann traps}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}

\usepackage{tikz}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  In a flat convex container with Neumann walls, every real excited
cubic standing wave has energy per particle and chemical potential
strictly more than one linear spectral gap above the ground state.
This holds at every positive mass. The multiplier estimate also
covers positive mixtures of powers. In two dimensions the first
complex excitation has both gaps asymptotic to $\pi\log M/|\Omega|$
at mean density $M$ on smooth simply connected domains and on
rectangles. Each such first excitation has one simple vortex at
sufficiently large density. We compute the square-root coefficients for
real waves on rectangles. Even a simple first positive linear
eigenvalue does not preserve the real growth law.

\end{abstract}

\section{Can a wave turn instead of changing sign?}

Take a rectangle twice as long as it is wide. At zero interaction
the lowest excitation is a single real mode. Its two halves have
opposite signs. At strong repulsion a strip of small density along
the dividing line costs energy. A complex wave can concentrate
the loss near a point by turning its phase around that point.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[thick] (0,0) rectangle (4,2);
\draw[thick] (5.4,0) rectangle (9.4,2);
\draw[very thick,dashed] (2,0)--(2,2);
\node at (1,1) {$+$};
\node at (3,1) {$-$};
\fill (7.4,1) circle (2pt);
\foreach \a in {0,45,...,315}{
 \draw[->] (7.4,1) ++(\a:.65) arc[start angle=\a,delta angle=36,radius=.65];
}
\node at (2,-.4) {line of zeros};
\node at (7.4,-.4) {phase winding};
\end{tikzpicture}
\caption{Two ways to leave the constant state. On the left the sign
changes across a line. On the right the phase makes a full turn
around a zero. The drawings indicate the geometry of the defects,
without predicting a vortex position or a transition density.}
\end{figure}

This changes the answer to an energy comparison. Bao and
Ruan~\cite[Proposition 4.2]{bao} give square-root growth for an
unequal rectangle and logarithmic growth for a square.
We recover the square coefficients on \emph{every} rectangle
for the least complex excitation. The leading square-root
coefficients in their unequal case instead describe the least
real excitation. The distinction already appears in a short
symmetry argument below. Getting the constants requires tracking
zeros that could approach a wall.

The competition between a real transition and a vortex also
appears on strips~\cite[Theorem~1]{asstrip} and in a strip
mountain-pass problem~\cite[Theorem~1.1]{anstrip}. We minimize
among all nonground stationary waves of the prescribed mass on
a bounded domain. We impose no sign, phase or reflection symmetry.
The logarithmic scale itself is familiar from Ginzburg--Landau
critical points~\cite[Theorem~2]{serfaty}. The issue here is
which defects the least excitation selects and what they cost
in each of the two gap measurements.

We start with a different question from the same
paper~\cite[Gap Conjecture IV]{bao}. Can the interaction push a
real excitation below the linear gap when the trap is flat?
The diameter estimate we use is the convex Poincar\'e inequality
of Payne and Weinberger~\cite{payne}. Our path passes through a
wave to which this estimate applies. That wave may have a
different mass. A heat estimate pays for the difference.

\section{Setting and real waves}\label{setting-and-real-waves}

Write \(\langle\cdot\rangle\) for volume average. On a bounded domain \(\Omega\) of diameter \(D\) consider

\[ -\Delta f+F(|f|^2)f=lf,\quad \partial_n f=0,\qquad
 M=\langle|f|^2\rangle>0.\]

The potential is constant and has been subtracted. Assume \(F\) increases strictly and continuously from zero to infinity, is \(C^1\) on \((0,\infty)\), and \(G(t)=2tF'(t)\) is positive and nondecreasing there with continuous extension by zero at zero. Put \(\Phi_F(t)=\int_0^t F(s)\,ds\). The energy per particle is

\[ E(f)=\langle|\nabla f|^2+\Phi_F(|f|^2)\rangle/M .\]

By Jensen the ground states are constants of modulus \(\sqrt M\). Both gaps subtract their corresponding ground values at the same \(M\). In a given scalar field the first excitation means any nonconstant stationary solution of least energy.

\begin{statementblock}{Theorem}{real}{All real excitations}

On a smooth bounded convex domain in any dimension take Neumann conditions and a constant potential, subtracted from all levels. Let \(\nu\) be the first positive Neumann eigenvalue of \(-\Delta\). Every nonconstant real classical stationary wave of mean square \(M\) satisfies

\[       l-F(M)>\nu\ \ge\ \pi^2/D^2 .                            \tag{1}\]

Here \(F(M)\) is the ground multiplier. For \(F(t)=t^r\), \(r>0\), the energy gap per particle is strictly above \(\nu/(r+1)\). For the cubic it is strictly above \(\nu\) at every mass. Both cubic constants are sharp. On an interval the small waves from the first positive Neumann mode have both gaps tending to \(\nu\), by simple eigenvalue bifurcation. The all-mass conclusion concerns only real waves and constant potentials.

\prooflink{real}{Completion}\end{statementblock}

\section{A path at fixed multiplier}\label{sec:1}

A fixed-mass path obtained by rescaling the positive and negative lobes cannot prove this. As a function of the mass given to one sign the quadratic part is affine and the interaction strictly convex. Stationarity gives a minimum. We keep the level fixed instead. The instability of nonconstant Neumann solutions on convex domains is due to Casten, Holland and Matano. See \href{https://arxiv.org/pdf/2004.05006\#page=20}{Nordmann, Section 4.1} for the derivative argument below. In the strictly convex cubic case a path through the least unstable solution already follows from \href{https://doi.org/10.1007/s00526-021-02106-2}{Caju, Gaspar, Guaraco and Matthiesen, Theorem 2.3 and Section 5.3}. We give the construction for the present hypotheses, allowing flat portions of the boundary. The quantitative step is to compare the action at the mean-zero crossing with the mass of the original wave, which need not lie on the path.

Write averages as \(\langle\cdot\rangle\) and put

\[ A_l(u)=\langle|\nabla u|^2+\Phi_F(u^2)-lu^2\rangle,\qquad
 J(t)=tF(t)-\Phi_F(t).\]

Every nonconstant solution \(f\) changes sign and has \(|f|<a\), where \(a^2=F^{-1}(l)\). Indeed \(l>0\) by testing with \(f\). Test above \(a\) and below \(-a\), then use the strong maximum principle and boundary lemma on the differences from the constants. Integrating the equation excludes a single sign. Moreover \(A_l(f)=-\langle J(f^2)\rangle<0\) by testing again.

At this same \(l\) choose a nonconstant solution \(u\) of least action. The uniform bound by \(a\) gives compactness in \(C^1\) by Neumann elliptic estimates. A minimizing sequence cannot approach zero by negativity or either other constant by sign change. The first Neumann eigenvalue of \(\mathcal L=-\Delta+F(u^2)+G(u^2)-l\) is negative. Otherwise each coordinate derivative \(u_i\) has nonnegative form, but differentiating the equation and integrating gives their sum as

\[        \frac12\int_{\partial\Omega}\partial_\nu|\nabla u|^2
        =-\int_{\partial\Omega}\mathrm{II}(\nabla u,\nabla u)\le0\]

with outward second fundamental form. Thus each nonzero \(u_i\) would be a first eigenfunction, nonvanishing up to the boundary. It vanishes at an extreme point of coordinate \(i\) by the Neumann condition, a contradiction.

\textbf{A path below the stationary action.} Move from \(u\) a small distance in either sign of the positive first eigenfunction. Both segments decrease action away from \(u\). The upper endpoint is a strict subsolution and the lower a strict supersolution by the negative eigenvalue and uniform differentiability. Both remain between \(-a\) and \(a\). Iterate the Neumann map

\[       T(v)=(-\Delta+K)^{-1}\big[(K+l-F(v^2))v\big]\]

with \(K>0\) large enough that the scalar right side increases on \([-a,a]\). This map preserves order and fixes the constants \(\pm a\). The two sequences therefore move monotonically outward and converge in \(C^1\) by compactness to solutions. The entire segment from \(v\) to \(T(v)\) stays below \(A_l(v)\). Indeed replace the concave function \(\Phi_F(t^2)-(l+K)t^2\) by its tangent at \(v\) pointwise, leaving the strictly convex quadratic part with mass coefficient \(K\). The resulting majorant touches at \(v\) and is minimized at \(T(v)\). Thus neither limit can be nonconstant by minimality, nor zero by negativity. Order forces the two limits to be \(a\) and \(-a\). Including the limits completes a continuous path.

It crosses a mean-zero \(w\) of negative action. Poincare and strict Jensen give, for \(s=\langle w^2\rangle\),

\[ -\langle J(f^2)\rangle\ \ge\ A_l(u)\ \ge\ A_l(w)
       >\Phi_F(s)-(l-\nu)s .\]

Indeed \(w^2\) cannot be constant. Hence \(l>\nu\) and minimizing the last expression gives \(\langle J(f^2)\rangle<J(F^{-1}(l-\nu))\). Since \(J'=G/2\) is positive and nondecreasing, Jensen gives (1). For powers the energy per particle is \((l+r\langle|\nabla f|^2\rangle/M)/(r+1)\), proving the stated weaker energy bound.

\textbf{A stronger energy consequence.} For powers choose the unique \(z>M^r\) satisfying \(z^{1+1/r}=M(z+\nu)\). Then

\[ E(f)-E(g)>\frac{z+\nu-M^r}{r+1}.\]

Indeed for \(l\ge z+\nu\) use strict positivity of kinetic energy. Below this threshold the action bound gives \(E(f)>l-r(l-\nu)^{1+1/r}/((r+1)M)\), decreasing for \(l>M^r+\nu\). At the threshold this equals \((z+\nu)/(r+1)\). Uniqueness follows by dividing the defining equation by \(z\). As \(M\to\infty\) the lower bound tends to \(\nu\) by the mean value theorem applied to \(z^{1/r}=M(1+\nu/z)\).

\begin{namedproof}{Theorem}{real}{Completion of the proof}

Suppose the gap is at most \(\nu\). Set \(\nu=1\) by scaling coordinates by \(\sqrt\nu\), amplitudes by \(1/\sqrt\nu\) and levels by \(1/\nu\). At the mean-zero crossing the wave would have to stay close to two constant values without paying enough kinetic energy to pass between them.

Put \(b=l-M\), \(x=\operatorname{Var}(f)/M\) and \(K=\langle|\nabla f|^2\rangle/M\ge x\), using volume probability. Testing the equation with \(f\) gives \(\operatorname{Var}(f^2)=M(b-K)\). Integrating against one gives \(b\langle f\rangle=\operatorname{Cov}(f,f^2)\), hence \(b^2(1-x)\le Mx(b-K)\). The assumed failure gives \(b+K\le2\). Thus \(0<\delta=b-1\le1-x<1\) and \(b-K\le2(1-x)\). Cancel to get

\[ (1+\delta)^2\le2Mx\le2M(1-\delta),\qquad
 \frac{\delta}{M}\le\frac{2\delta(1-\delta)}{(1+\delta)^2}
 \le\frac14,\]

where the last inequality is \((1-3\delta)^2\ge0\).

At the crossing put \(z=w/\sqrt s\), \(q^2=\langle(z^2-1)^2\rangle\) and \(d=\langle|\nabla z|^2\rangle-1\ge0\). Since \(A_l(w)\le A_l(f)\le M(M/2+1-l)\), completing the square gives

\[ (s-M-\delta)^2+s^2q^2+2sd\le\delta^2 .\]

Hence \(s\ge M\), \(q\le1/4\) and \(d\le\delta^2/(2M)\le1/8\).

Set \(H(t)=(3t-t^3)/2\) on \([-1,1]\) and extend constantly on each side. Then \(|H(t)-t|\le |1-t^2|/2\) everywhere and \(1-H(t)^2\le(1-t^2)^2\) by factoring out \((1-t^2)^2\) inside the interval. Thus \(y=H(z)\) has \(|y|\le1\), \(|\langle y\rangle|\le q/2\) and variance at least \(1-5q^2/4\ge59/64\). Yet \(\langle|\nabla y|\rangle\le3q\sqrt{1+d}/2\) by Cauchy-Schwarz. Neumann heat flow \(P_t\) with generator \(\Delta\) makes these two estimates incompatible. Spectral decay and integration by parts give

\[ (1-e^{-1})\operatorname{Var}(y)\le\langle y(y-P_1y)\rangle
 =\int_0^1\langle\nabla y\cdot\nabla P_t y\rangle\,dt
 \le\tfrac32\sqrt2\,q\sqrt{1+d}.\]

Indeed for \(v=P_t y\), \(v^2+2t|\nabla v|^2\) has heat operator \(-4t|D^2v|^2\le0\) and nonpositive outward derivative by convexity. Thus \(|\nabla v|\le1/\sqrt{2t}\) by the maximum principle, first starting with \(P_\epsilon y\) and passing to the limit. The left side exceeds \(295/512\) since \(1-e^{-1}>5/8\). The right side is at most \(288/512\), a contradiction.\end{namedproof}

\textbf{Why convexity matters.} On \([-1,1]\) instead take a smooth even nonnegative barrier \(tB\) with \(B>0\) on \((-1/3,1/3)\) and zero elsewhere. For the cubic, the least odd energy and ground energy at fixed mass coalesce as \(t\to\infty\), for either Dirichlet or Neumann ends. Indeed bounded-energy sequences are compact in \(L^2\) and any limit vanishes on the barrier. The limiting minimum is attained with equal masses on the two remaining intervals by convexity in the density and reflection. Either choice of relative sign attains it, giving matching trials by zero extension and the reverse bound by lower semicontinuity. The odd minimizer is stationary by odd reflection of the positive half-interval minimizer. Thus even a first-gap bound independent of the potential fails if convexity is dropped.

\section{What changes for complex waves}\label{sec:2}

On a rectangle with unequal sides the first positive Neumann eigenvalue is simple. Does this force the least excited wave to remain real up to phase as the mass grows? No. A complex wave can wind around a point. Its cost grows only logarithmically, whereas the cost of a real change of sign grows at least as the square root of the mass.

\begin{statementblock}{Theorem}{growth}{The two growth laws}

Fix a smooth bounded convex domain or a rectangular box in dimension \(d\ge2\). Use volume averages and subtract the constant potential. For nonconstant complex Neumann solutions put

\[ -\Delta f+|f|^2f=lf,\quad M=\langle |f|^2\rangle,\quad
 b=l-M,\quad
 h=\frac{\langle |\nabla f|^2+|f|^4/2\rangle}{M}-\frac M2 .\]

Thus \(b\) is the multiplier gap and \(h\) the energy gap per particle from a constant wave. For the first positive Neumann eigenvalue \(\nu\) of \(-\Delta\), every such solution satisfies

\[ M\le\nu\ \Longrightarrow\ b>\nu,\qquad
 M\le\nu/2\ \Longrightarrow\ h>\nu .\]

At each \(M>0\) select a nonconstant stationary wave of least energy over the indicated field. As \(M\to\infty\) both its gaps have order

\[ \begin{cases}
 \log M & \text{over the complex numbers},\\
 \sqrt M & \text{over the reals}.
 \end{cases}\]

The constants can depend on the domain. The lower bounds apply to every nonconstant solution over the respective field. In particular every complex first excitation eventually has nonconstant phase even modulo sign. The bounds by \(\nu\) at intermediate masses remain open here for complex waves.

\prooflink{growth}{Completion}\end{statementblock}

\textbf{Small mass.} Write \(\rho=|f|^2\), \(K=\langle|\nabla f|^2\rangle/M\) and \(x=1-|\langle f\rangle|^2/M\). Testing with \(f\), integrating the equation and using Cauchy-Schwarz give

\[ 2h=b+K,\quad \operatorname{Var}(\rho)=M(b-K),\quad
 b^2(1-x)\le Mx(b-K),\quad K\ge\nu x .\]

Indeed \(b\langle f\rangle=\langle(\rho-M)(f-\langle f\rangle)\rangle\). Also \(b>K\). A constant modulus would allow a global phase \(\varphi\) by simple connectivity. Testing \(\operatorname{div}(\rho\nabla\varphi)=0\) by \(\varphi\) with zero normal flux forces constant phase.

Divide \(M,b,h,K\) by \(\nu\) so that \(\nu=1\). Then \(0<x\le1\). If \(b\le1\), the identity

\[ b^2(1-x)-x(b-x)=(b-x)^2+bx(1-b)>0\]

forces \(M>1\). If \(h\le1\), then \(x<b\le2-x\) and \(M\ge(1-x)b^2/[x(b-x)]\). The minimum of \(b^2/(b-x)\) on this interval occurs at \(\min(2x,2-x)\). Hence \(M\ge4(1-x)\) for \(x\le2/3\), and \(M\ge(2-x)^2/(2x)\) otherwise. Both exceed \(1/2\).

\textbf{The cost of a zero.} Return to the original units and put \(U=f/\sqrt l\), \(\epsilon=l^{-1/2}\). Then \(-\Delta U=\epsilon^{-2}(1-|U|^2)U\) and \(|U|\le1\) by truncation. Every nonconstant solution has a zero on the closure. Otherwise the phase argument above applies and integrating the equation after rotation to positive values forces \(U\) constant. Testing the equation gives the Ginzburg-Landau energy

\[ \int_\Omega\left(\frac{|\nabla U|^2}2+
            \frac{(1-|U|^2)^2}{4\epsilon^2}\right)
   =|\Omega|\frac{l^2-\langle\rho^2\rangle}{4l}
   \le |\Omega|\,b/2 .\]

For small \(\epsilon\) a zero costs at least \(c_\Omega|\log\epsilon|\) in this integral. Here are the precise local inputs. \href{https://arxiv.org/pdf/1801.03987v1\#page=15}{Cheng, Theorem 5.1} and \href{https://arxiv.org/pdf/1801.03987v1\#page=23}{Corollary 5.6} exclude a zero at an interior ball center or anywhere in a smaller boundary half-ball if the energy on the unit chart is below a sufficiently small multiple of \(|\log\epsilon|\). Use finitely many smaller boundary charts as in Cheng\textquotesingle s Remark 2.6 and a fixed interior radius on the remaining compact set. Scaling by a fixed radius \(r\) in dimension \(n\) replaces \(\epsilon\) by \(\epsilon/r\) and multiplies the energy by \(r^{2-n}\). For boxes, even reflection across the faces gives the interior equation also across edges and corners, with bounded energy multiplicity on a fixed neighborhood. In dimension two first extend constantly in an extra coordinate and use the local three-dimensional estimates on a fixed slab away from its ends. Its energy is the original energy times the thickness. As \(l\ge M\) and \(h\ge b/2\), this proves both logarithmic lower bounds.

For real waves the fixed-level path gives a mean-zero \(w\) with \(A_l(w)\le A_l(f)\). The path proof also works on boxes. Even reflection gives the elliptic estimates and the boundary integral for the coordinate derivatives vanishes on every face. A nonzero coordinate derivative vanishes on its two normal faces, ruling out a principal eigenfunction. Put \(v=w/\sqrt l\) and \(q^2=\langle(1-v^2)^2\rangle\). Adding \(l^2/2\) to both actions and dividing by \(l\) gives

\[ \langle|\nabla v|^2\rangle+lq^2/2
 \le (l^2-\langle\rho^2\rangle)/(2l)\le b .\]

If \(q\ge1/2\) this suffices. Otherwise the clipped cubic \(H\) above gives \(|H(v)|\le1\) and \(\operatorname{Var}(H(v))\ge1-5q^2/4\). The \(L^1\) Poincare inequality therefore gives \(0<c_\Omega\le\langle|\nabla H(v)|\rangle
\le3q\sqrt{\langle|\nabla v|^2\rangle}/2\). The arithmetic-geometric mean inequality now gives \(b\ge c_\Omega\sqrt l\).

\begin{namedproof}{Theorem}{growth}{Completion of the proof}

Write \(f=\sqrt M\,u\) with \(\langle|u|^2\rangle=1\). Minimize the maximum of the excess

\[   \mathcal E_M(u)=
   \langle|\nabla u|^2+M(|u|^2-1)^2/2\rangle\]

over continuous fillings of the circle of complex constants by a disk in this sphere in \(H^1\cap L^4\). In the real case use paths joining the two constant signs. Every filling hits a wave of mean zero by degree, or by the intermediate value theorem. The maximum is thus at least \(\nu\).

The minimax level is critical by the deformation lemma. Indeed the sphere is a closed smooth Banach submanifold. A bounded Palais-Smale sequence is bounded in \(H^1\cap L^4\) and has a weakly converging subsequence converging strongly in \(L^2\). Testing radially gives bounded multipliers. Test the equations with vanishing residual against the difference from the weak limit. Gradient monotonicity and

\[ \operatorname{Re}\big[(|z|^2z-|w|^2w)\overline{(z-w)}\big]
 \ge |z-w|^4/4\]

give strong convergence. Thus if there were no critical point at that level one could lower the maximum of a near-minimizing filling while fixing its boundary. Weak critical points are bounded by the same truncation as above and hence regular by elliptic estimates, with reflection for boxes. The infimum over nonconstant stationary states is attained by the same compactness. It cannot be zero. Otherwise \(b\le2h\to0\) and the corresponding waves, bounded by \(\sqrt l\), would have a uniformly converging subsequence by elliptic estimates. Its limit would be a nonzero constant, contradicting the existence of a zero in each wave.

For the complex filling set \(z=x_1+i x_2\) and normalize

\[   \frac{z-a}{\max(|z-a|,M^{-1/2})},\quad a\in\mathbb C ,\]

to unit mean square. At radial infinity the limits \(-a/|a|\) trace the constant circle. This is the translated vortex of \href{https://arxiv.org/pdf/1612.00544\#page=11}{Stern, (4.1)-(4.6)}, also used by \href{https://arxiv.org/pdf/1801.03987v1\#page=43}{Cheng, (8.4)}, here normalized at every parameter to preserve mass. Translation and the limits at infinity give continuity in \(H^1\cap L^4\) by dominated convergence at fixed \(M\). For large \(M\) the core has volume \(O_\Omega(M^{-1})\) by bounded cross sections. Thus normalization changes amplitudes by a factor \(1+O_\Omega(M^{-1})\) and the interaction excess stays bounded. The squared gradient is at most \(2M\) in the core and \(|z-a|^{-2}\) outside before normalization. Integrating in the first two coordinates gives \(O_\Omega(1+\log M)\) uniformly in \(a\). For real waves move \(\max(-1,\min(1,\sqrt M(x_1-s)))\) across the domain, again normalizing. The transition strip has volume \(O_\Omega(M^{-1/2})\) and the squared slope is at most \(M\), giving cost \(O_\Omega(\sqrt M)\). This proves the upper orders since \(b\le2h\).\end{namedproof}

\textbf{Unequal boxes.} \href{https://bpb-us-w2.wpmucdn.com/blog.nus.edu.sg/dist/4/11813/files/2019/08/Gap-GPE.pdf\#page=28}{Bao and Ruan, Proposition 4.2(i), (4.18)} give square-root growth for both gaps when \(L_1>L_2\). Their unit wave \(\phi\) at coupling \(\beta\) gives \(f=\sqrt{2\beta}\,\phi\), \(M=2\beta/|\Omega|\) and twice their gaps here. Thus (4.18) fails at large coupling for the least energy excitation in the complex class of (1.9)-(1.10) and Section 4.2. Its growth order agrees with the real restriction. We determine the leading coefficients below.

One can see the contradiction on a centered rectangle without minimax or any Ginzburg-Landau estimate. Minimize \(\mathcal E_M\) on the same sphere subject to

\[ u(-x,y)=-\overline{u(x,y)},\qquad
 u(x,-y)=\overline{u(x,y)} .\]

The centered trial \(a=0\) belongs to this class and no constant does. Weak compactness and strong \(L^2\) convergence give a minimizer. It is stationary on the whole sphere since averaging any tangent vector over the two commuting symmetries preserves the first variation and gives a tangent vector in the class. Outside the core the trial\textquotesingle s gradient integral before normalization is at most \(2\pi\log(R\sqrt M)\) for a fixed enclosing radius \(R\). The core and the interaction cost only a bounded amount. Consequently every complex first excitation on the rectangle has

\[ h\le\frac{\pi}{|\Omega|}\log M+O_\Omega(1),\quad b\le 2h .\]

No assumption that the symmetric minimizer itself comes first is needed.

\section{The sharp planar constants}\label{sec:3}

\begin{statementblock}{Theorem}{plane}{Exact leading coefficients}

On every smooth bounded convex plane domain and every rectangle, both complex first gaps satisfy

\[               h,\ b\ \sim\ \frac{\pi}{|\Omega|}\log M.           \tag{2}\]

On a rectangle of side lengths \(L_1\ge L_2\), the real first gaps satisfy

\[ h\sim\frac{4\sqrt2}{3L_1}\sqrt M,\qquad
 b\sim\frac{2\sqrt2}{L_1}\sqrt M.                                 \tag{3}\]

Every complex first excitation in (2) has exactly one zero, of degree \(1\) or \(-1\), for all sufficiently large \(M\). The same proof of (2) and the zero count works on any smooth bounded simply connected plane domain. Simple connectivity forces a zero. The disk filling uses neither convexity nor simple connectivity.

\prooflink{plane}{Completion}\end{statementblock}

\subsection{A zero that may approach the wall}\label{a-zero-that-may-approach-the-wall}

The translated vortex already gives the sharp upper coefficient in (2) for \(h\). Integrate \(|z-a|^{-2}\) outside the core up to a fixed enclosing radius when \(a\) is within distance one of the domain. Farther away the integral is bounded. Hence \(h\le\pi\log M/|\Omega|+O(1)\) and \(b=O(\log M)\).

Let \(F(r)\) denote the Ginzburg-Landau energy of \(U\) on a ball of radius \(r\) intersected with the domain, and \(P(r)\) its potential part. For total energies use subscripts \(\Omega\). Testing the equation gives

\[ F_\Omega=\frac{|\Omega|}{2l}(M h+b^2/2),\qquad
 P_\Omega=\frac{|\Omega|}{4l}\big[2M(b-h)+b^2\big].               \tag{4}\]

In particular \(F_\Omega\le\pi|\log\epsilon|+O(1)\).

Choose any zero \(x_\epsilon\). For each \(\eta>0\) a fixed \(R_\eta\) suffices for the potential integral in \(B(x_\epsilon,R_\eta\epsilon)\cap\Omega\) to be at least \(\pi/2-\eta\). Otherwise blow up by \(\epsilon\) along a sequence on which this fails for increasing radii. Local elliptic compactness up to a moving smooth Neumann boundary, or even reflection on a rectangle, gives a bounded solution with a zero on the plane, half-plane or quadrant. The constant zero limit is excluded by finite potential integral. Reflect in any limiting walls. By \href{https://sites.math.rutgers.edu/~brezis/PUBlications/136-journal.pdf\#page=1}{Brezis, Merle and Riviere, Theorem 1 and Remarks 1.1-1.2} the resulting entire solution has potential integral \(\pi d^2/2\), where \(|d|\) is its absolute degree at infinity. A reflection forces degree zero, hence constancy. Without a wall the integral is at least \(\pi/2\). Both contradict failure.

\textbf{Recover the logarithm at every scale.} On an interior ball, or one centered on a flat wall with all encountered sides passing through its center, the stress identity gives \(rF'(r)\ge2P(r)\). On a smooth wall, centered at \(y\) on that wall, one has

\[        (1+Cr)r F'(r)\ge2P(r)-Cr F(r)                            \tag{5}\]

for almost every small \(r\), uniformly in \(y\). Indeed the stress \(S=eI-(\nabla U)^T\nabla U\) with energy density \(e\) has zero divergence and trace twice the potential density. Integrate against the radial field \(x-y\). At a curved wall subtract \([(p-y)\cdot n(p)]n(p)\), where \(p\) is nearest boundary projection. This correction is \(O(r^2)\) with derivative \(O(r)\). The field is now tangent and the wall flux vanishes. On the sphere the radial flux is at most \(re\), and the correction costs \(Cr^2 e\). This proves (5).

Here are details of the change of center. Start at radius \(R_\eta\epsilon\) around the zero. Increase the radius up to the distance to the nearest wall, or skip this stage if the wall is closer. Recenter on the nearest point and double the current radius to include the preceding ball. Continue up to a small fixed radius. On a rectangle, if a second side intervenes, repeat the operation at the corner. Stop before reaching an opposite parallel side. In all cases one can stop at a radius between \(r_0\) and \(4r_0\) for any sufficiently small fixed \(r_0\). Stop upon reaching \(r_0\), switching only at walls encountered earlier. Take \(4r_0\) below the tubular radius or shortest side. The changes discard at most \(2\log 2\) of logarithmic length, and energy never decreases at a change.

Across the remaining intervals integrate (5), using \(F(r)\le F_\Omega\) and the retained potential mass. This gives

\[ F_\Omega\ge(\pi-2\eta)(|\log\epsilon|-O_{\eta,r_0}(1))
                     -C r_0 F_\Omega .\]

First take the limit, then \(r_0,\eta\downarrow0\). Thus \(F_\Omega\sim\pi|\log\epsilon|\). Also \(P_\Omega=o(|\log\epsilon|)\). Indeed at radius \(\epsilon^\delta\) for \(0<\delta<1\), or up to a factor four across switches, the retained potential mass is \(O(1/\delta)\) by integrating (5) over the remaining scales. Up to that radius the preceding lower estimate already accounts for \((\pi-2\eta)(1-\delta)|\log\epsilon|-o(|\log\epsilon|)\) of the total energy. Bound all exterior potential by the remaining energy and send \(\eta,\delta\) to zero. Equation (4) proves (2).

The same saturation shows that every blowup about a zero is an entire solution of absolute degree one. Indeed any larger potential integral on a fixed rescaled ball would increase the leading coefficient. The distance to the wall divided by \(\epsilon\) must therefore diverge, by the reflection argument.

\textbf{One vortex.} Suppose two zeros have separation \(d\) with \(d/\epsilon\to\infty\). Around each zero run the preceding ball growth to target radius \(\min(d/32,r_0)\). The resulting regions are disjoint since each radius increases by at most a factor four over its target and the center displacement is at most the final radius. If \(2d<r_0\), start again at radius \(2d\) around the first zero. This region contains both preceding ones. Grow to target \(r_0\), switching immediately if necessary. Both potential contributions now remain inside. The separate and common stages together give

\[ F_\Omega\ge2(\pi-2\eta)(|\log\epsilon|-O_{\eta,r_0}(1))
                  -C r_0 F_\Omega ,\]

since the separate logarithmic length plus the common length is \(|\log\epsilon|-O_{\eta,r_0}(1)\). This contradicts saturation.

For bounded \(d/\epsilon\) take a blowup at the first zero. By \href{https://www.persee.fr/doc/cras_0764-4442_1996_num_323_6_25372?pageId=T2_594}{Mironescu, Theorem 1} the degree-one or degree-minus-one limit is the standard vortex up to rigid symmetries. It has exactly one zero with invertible derivative. Local \(C^1\) convergence rules out a second zero, even one converging to the first, since on a small fixed ball all derivatives are uniformly close to that invertible matrix. The same argument proves simplicity of the surviving zero.

\subsection{A real interface bisects the rectangle}\label{a-real-interface-bisects-the-rectangle}

Replace the clipped linear real sweep by \(\tanh(\sqrt{M/2}(x_1-s))\), again normalizing. The squared mass deficit is \(O(M^{-1/2})\) uniformly, so normalization changes the cost by \(O(1)\) by expansion. Integrating the full transition uses \(\int_{\mathbb R}\operatorname{sech}^4 t\,dt=4/3\) and gives \(h\le(4\sqrt2/3L_1)\sqrt M+O(1)\). Thus \(b=O(\sqrt M)\).

For the reverse bound use the mean-zero crossing \(v\) from the real lower estimate. The path stays between the two constants, so \(|v|\le1\). By (4) and comparison of actions,

\[ \int_\Omega (|\nabla v|^2+l(1-v^2)^2/2)\le 2 F_\Omega .\]

Divide by \(\sqrt l\). The left side controls the total variation of \(\sqrt2(v-v^3/3)\) by the arithmetic-geometric mean inequality. Bounded variation compactness and \(\langle(1-v^2)^2\rangle\to0\) give a subsequential two-phase limit. The phases have equal area by zero mean. Lower semicontinuity costs at least \(4\sqrt2/3\) times their relative perimeter.

This perimeter is at least \(L_2\). Reflect in both directions to the torus with periods \(2L_1,2L_2\). Area and perimeter quadruple. For smooth cuts any essential boundary loop requires at least two such loops by homology, each of length at least \(2L_2\). Otherwise the outermost contractible loops bound disjoint disks containing one of the phases. Lift the disks to the plane and sum the planar isoperimetric bounds to obtain at least \(\sqrt{8\pi L_1L_2}\) in the half-area limit. Smooth approximation with convergence of areas and perimeters gives the claim. Thus (4) yields the lower coefficient for \(h\).

\begin{namedproof}{Theorem}{plane}{Completion of the proof}

Finally the real \(U\) has asymptotically equal gradient and potential energies at scale \(1/\epsilon\). Apply \href{https://maths-people.anu.edu.au/~john/Assets/Research\%20Papers/Phase.pdf\#page=5}{Hutchinson and Tonegawa, Theorem 1(1)} after even periodic reflection. Their potential is \((1-U^2)^2/4\), the forcing vanishes, \(|U|\le1\) and the scaled energies \(\epsilon F\) are locally bounded. Use a smooth compactly supported partition cutoff summing to one under period translations to integrate over a period without a boundary error. Each term is four times the original rectangle integral by reflection. The subsequence conclusion applies along every sequence, so \(2P_\Omega=F_\Omega+o(\sqrt M)\). Now (4) gives (3).\end{namedproof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments and wrote the manuscript. Separate AI readings
covered the real gap proof and the comparison of growth orders.
A fresh AI reader checked the assembled proofs, including the
planar coefficients and the count of zeros. There has been no
external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{PW60}

\bibitem[AN25]{anstrip}
Amandine Aftalion and Luc Nguyen.
\newblock Mountain pass for the {Ginzburg--Landau} energy in a strip: solitons and solitonic vortices, 2025.
\newblock URL: \url{https://arxiv.org/abs/2512.01506}.

\bibitem[AS22]{asstrip}
Amandine Aftalion and Etienne Sandier.
\newblock Solitons and solitonic vortices in a strip, 2022.
\newblock URL: \url{https://arxiv.org/abs/2205.06031}.

\bibitem[BR18]{bao}
Weizhu Bao and Xinran Ruan.
\newblock Fundamental gaps of the {Gross--Pitaevskii} equation with repulsive interaction.
\newblock {\em Asymptotic Analysis}, 110:53--82, 2018.
\newblock \href {https://doi.org/10.3233/ASY-181477} {\path{doi:10.3233/ASY-181477}}.

\bibitem[PW60]{payne}
L.~E. Payne and H.~F. Weinberger.
\newblock An optimal {Poincar\'e} inequality for convex domains.
\newblock {\em Archive for Rational Mechanics and Analysis}, 5:286--292, 1960.

\bibitem[Ser03]{serfaty}
Sylvia Serfaty.
\newblock Stability in 2d {Ginzburg--Landau} passes to the limit, 2003.
\newblock URL: \url{https://courant.nyu.edu/~serfaty/gl11.pdf}.

\end{thebibliography}
\end{document}